\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\ULC}{\operatorname{ULC}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{A sharp condition for ultra log-concavity of gamma-positive polynomials}
\hypersetup{pdftitle={A sharp condition for ultra log-concavity of gamma-positive polynomials},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
A symmetric polynomial $h(x)$ with center of symmetry $n/2$ is a linear combination of the polynomials $x^k(1+x)^{n-2k}$, and the coefficients form its gamma vector. We show that if the gamma vector is ultra log-concave of order $n$ and has no internal zeros, then so is the sequence of coefficients of $h$. Br\"and\'en, Ferroni, and Jochemko proved this under the stronger assumption that the gamma vector is ultra log-concave of order $n/2$, rounded down. The order $n$ in the assumption cannot be replaced by $n+1$. We also show that a triangular array that comes from a continued fraction with decreasing coefficients is log-concave along its antidiagonals. The two results together give a proof without numerical estimates of a conjecture of Defant, Engen, and Miller on uniquely sorted permutations, which was first proved by Davis with interval arithmetic. The main results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $m$ be a nonnegative integer. A sequence $v_0,v_1,\dots$ of nonnegative numbers is \emph{ultra log-concave of order $m$} if $v_k=0$ for $k>m$ and
\[
\left(\frac{v_k}{\binom mk}\right)^2\ge\frac{v_{k-1}}{\binom m{k-1}}\cdot\frac{v_{k+1}}{\binom m{k+1}}\qquad(1\le k\le m-1).
\]
It has \emph{no internal zeros} if $v_i\ne0\ne v_k$ and $i<j<k$ imply $v_j\ne0$. We write $\ULC(m)$ for the set of the sequences with both properties, and we say that a polynomial is in $\ULC(m)$ if its sequence of coefficients is. The condition becomes weaker when $m$ grows: $\ULC(m)\subset\ULC(m+1)$.

Let $h(x)$ be a polynomial with $h(x)=x^nh(1/x)$. There are unique numbers $\gamma_k$ with
\begin{equation}\label{eq:gamma}
h(x)=\sum_{0\le k\le n/2}\gamma_k\,x^k(1+x)^{n-2k}.
\end{equation}
Br\"and\'en, Ferroni, and Jochemko \cite[Theorem~3.4]{bfj} proved that if $(\gamma_k)\in\ULC(\lfloor n/2\rfloor)$, then $h\in\ULC(n)$. Their proof uses Lorentzian polynomials. They also asked whether the analogous statement is true for log-concavity. Ferroni, Panova, and Venturello \cite{fpv} proved this, and Liu and Xiao \cite{lx} generalized their result to the matrices with the entries $\binom{d-\alpha k}{n-k}$. We show that for ultra log-concavity a weaker assumption suffices.

\begin{theorem}\label{thm:main}
Let $h$ and $\gamma_k$ be as in \eqref{eq:gamma}. If $(\gamma_k)\in\ULC(n)$, then $h\in\ULC(n)$.
\end{theorem}

The assumption cannot be weakened to $(\gamma_k)\in\ULC(n+1)$. For $n=4$ let $\gamma=(1,50,1000)$. Then $(50/5)^2=1000/10$, so $\gamma\in\ULC(5)$. But $h=(1,54,1106,54,1)$ and $(54/4)^2=182.25<1106/6$, so $h\notin\ULC(4)$.

The second result is about a triangular array. Let $d_0,d_1,\dots$ be positive numbers, and define $r_k(m)$ for $k,m\ge0$ by
\begin{equation}\label{eq:rec}
r_k(0)=1,\qquad r_0(m)=0\ \ (m\ge1),\qquad r_{k+1}(m)=r_k(m)+d_k\,r_{k+2}(m-1)\ \ (m\ge1).
\end{equation}
These are the numbers in the expansion of a continued fraction. The formal power series $R_k(y)=\sum_mr_k(m)y^m$ satisfy $R_0=1$ and $R_{k+1}=R_k+d_k\,y\,R_{k+2}$, so
\[
R_1(y)=\cfrac{1}{1-\cfrac{d_0y}{1-\cfrac{d_1y}{1-\cdots}}} .
\]

\begin{theorem}\label{thm:frac}
If $d_0\ge d_1\ge d_2\ge\cdots>0$, then $r_{k+1}(m+1)^2\ge r_k(m+2)\,r_{k+2}(m)$ for all $k,m\ge0$.
\end{theorem}

For fixed $k=1$ the sequence $r_1(0),r_1(1),\dots$ is a Stieltjes moment sequence, so it is log-convex. In this sense the direction of the antidiagonals is important.

\emph{Uniquely sorted permutations.} A permutation is \emph{uniquely sorted} if it has exactly one preimage under the stack-sorting map of West. Let $A_{N+1}(\ell)$ be the number of uniquely sorted permutations of length $2N+1$ with first entry $\ell$. Defant, Engen, and Miller \cite{dem} introduced these numbers. Their sum over $\ell$ is the term $A_{N+1}$ of Lassalle's sequence $1,1,5,56,1092,\dots$. They conjectured that the sequence $A_{N+1}(1),\dots,A_{N+1}(2N+1)$ is log-concave \cite[Conjecture~7.1]{dem}. Singhal \cite{si} proved that it is unimodal, and he checked the conjecture for $N\le53$. Davis \cite{da} proved the conjecture in November 2026 by a uniform estimate that is verified with interval arithmetic, together with the finite calculation for $N\le53$. We obtain a proof that needs no numerical estimates and no separate treatment of small~$N$. The only computer algebra in it is the expansion of one polynomial in Lemma~\ref{lem:point}.

\begin{theorem}[Davis]\label{thm:dem}
For every $N\ge0$ the sequence $A_{N+1}(1),A_{N+1}(2),\dots,A_{N+1}(2N+1)$ is log-concave.
\end{theorem}

\section{Proof of Theorem~\ref{thm:main}}
For $a+b=n$ and $k\ge0$ let
\[
w_{a,b}(k)=\frac{\binom ak\binom bk}{\binom{n-k}k}=\frac{(n-2k)!}{k!\,(n-k)!}\cdot\frac{a!}{(a-k)!}\cdot\frac{b!}{(b-k)!}
\]
for $k\le\min(a,b)$, and $w_{a,b}(k)=0$ for $k>\min(a,b)$. Let $V_k=\gamma_k/\binom nk$ for $k\le n/2$ and $V_k=0$ for $k>n/2$. The coefficient of $x^a$ in $h$ is $\sum_k\gamma_k\binom{n-2k}{a-k}$, and $\binom nk\binom{n-2k}{a-k}=\binom naw_{a,b}(k)$. So if $h_a$ is the coefficient of $x^a$ in $h$, then
\[
c_a:=\frac{h_a}{\binom na}=\sum_kw_{a,n-a}(k)\,V_k .
\]
The sequence $(V_k)$ is log-concave without internal zeros, and hence
\begin{equation}\label{eq:exch}
V_{i+1}V_j\ge V_iV_{j+1}\qquad(i\le j).
\end{equation}
We have to show that $c_a^2\ge c_{a-1}c_{a+1}$ for $1\le a\le n-1$. Since $c_a=c_{n-a}$, we may assume that $a\le b:=n-a$. We write
\[
w=w_{a,b},\qquad w'=w_{a-1,b+1},\qquad w''=w_{a+1,b-1}.
\]

\begin{lemma}\label{lem:point}
For $0\le i,j\le a+1$ we have, with $w(-1)=0$,
\begin{equation}\label{eq:P}
2w(i)w(j)-w'(i)w''(j)-w'(j)w''(i)\ \ge\ \frac{b+1}a\cdot\frac{(j-i+1)\,w(i-1)w(j)+(i-j+1)\,w(i)w(j-1)}{n-i-j+2} .
\end{equation}
For $i=j=a+1$ both numerators are $0$, and the right-hand side is read as $0$.
\end{lemma}
\begin{proof}
Both sides are symmetric in $i$ and $j$, so let $i\le j$. For $k\le a$ we have
\begin{align*}
w'(k)&=\frac{(b+1)(a-k)}{a(b+1-k)}\,w(k),\qquad w''(k)=\frac{(a+1)(b-k)}{b(a+1-k)}\,w(k),\\
w(k-1)&=\frac{k(n-2k+2)(n-2k+1)}{(n-k+1)(a-k+1)(b-k+1)}\,w(k).
\end{align*}

Let $j\le a$. We divide \eqref{eq:P} by $w(i)w(j)>0$ and obtain an inequality between rational functions of $i,j,a,b$. We put $j=i+p$, $a=j+q$, and $b=a+r$ with $p,q,r\ge0$. The difference of the two sides is a fraction with the denominator
\[
a\,b\,(b+1-i)(b+1-j)(n-i+1)(n-j+1)(n-i-j+2),
\]
and its numerator is a polynomial in $i,p,q,r$ in which all $194$ coefficients are positive. In the file \path{GuPoint.lean} it is written as $2i+2p+2q+r+1$ times a polynomial with $104$ positive coefficients, and the identity is checked there.

Let $j=a+1$ and $i\le a$. Then $w(j)=w'(j)=0$ and $w(a)=1$, and $w''(a+1)$ is $1$ if $b\ge a+2$ and $0$ otherwise. The left-hand side is $-w'(i)w''(a+1)\ge-w'(i)$. The right-hand side is
\[
\frac{b+1}a\cdot\frac{(i-a)\,w(i)}{b+1-i}=-w'(i).
\]
For $i=j=a+1$ both sides are $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We multiply \eqref{eq:P} by $V_iV_j\ge0$ and take the sum over all $i,j$ with $0\le i,j\le a+1$. The left-hand side becomes $2(c_a^2-c_{a-1}c_{a+1})$. On the right-hand side the two summands give the same sum. So
\begin{align*}
c_a^2-c_{a-1}c_{a+1}&\ge\frac{b+1}a\sum_{i,j}V_iV_j\frac{(j-i+1)\,w(i-1)w(j)}{n-i-j+2}
=\frac{b+1}a\sum_{i,j}V_{i+1}V_j\frac{(j-i)\,w(i)w(j)}{n-i-j+1}\\
&=\frac{b+1}{2a}\sum_{i,j}\frac{w(i)w(j)}{n-i-j+1}\,(j-i)\bigl(V_{i+1}V_j-V_iV_{j+1}\bigr)\ \ge\ 0 .
\end{align*}
Here we first replaced $i$ by $i+1$, and then we took the mean of the sum and the sum with $i$ and $j$ exchanged. Only $i,j\le a$ contribute, so $n-i-j+1>0$. The last inequality is \eqref{eq:exch}.

It remains to show that $h$ has no internal zeros. We have $h_a\ne0$ if and only if there is a $k$ with $\gamma_k\ne0$ and $k\le\min(a,n-a)$. If $a<a'<a''$, then $\min(a',n-a')$ is at least $\min(a,n-a)$ or at least $\min(a'',n-a'')$. So $h_a\ne0\ne h_{a''}$ implies $h_{a'}\ne0$.
\end{proof}

\begin{remark}
The same argument proves the theorem of Ferroni, Panova, and Venturello \cite{fpv} for log-concave sequences. Let $w_{a,b}(k)=\binom{n-2k}{a-k}$ and $V_k=\gamma_k$. Then
\[
2w(i)w(j)-w'(i)w''(j)-w'(j)w''(i)\ge\frac{(j-i+1)\,w(i-1)w(j)+(i-j+1)\,w(i)w(j-1)}{n-i-j+2},
\]
with equality for $1\le i,j\le a$. As above we obtain
\[
h_a^2-h_{a-1}h_{a+1}\ge\frac12\sum_{i,j}\frac{(j-i)}{n-i-j+1}\binom{n-2i}{a-i}\binom{n-2j}{a-j}\bigl(\gamma_{i+1}\gamma_j-\gamma_i\gamma_{j+1}\bigr)\ge0 .
\]
This case is not part of the formalization.
\end{remark}

\section{Proof of Theorem~\ref{thm:frac}}
All $r_k(m)$ are nonnegative, and $r_k(m)>0$ for $k\ge1$. By \eqref{eq:rec} the number $r_k(m)$ is weakly increasing in $k$, and
\begin{equation}\label{eq:sum}
r_k(m+1)=\sum_{p=0}^{k-1}d_p\,r_{p+2}(m).
\end{equation}

\begin{lemma}\label{lem:minor}
Let $d_0,d_1,\dots$ be arbitrary positive numbers.
\begin{enumerate}
\item[(a)] If $i\le k$ and $l\le m$, then $r_i(l)\,r_k(m)\ge r_i(m)\,r_k(l)$.
\item[(b)] We have $r_k(m+1)\,r_{k+1}(m+1)\ge r_k(m+2)\,r_{k+1}(m)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We use induction on $l$. For $l=0$ the claim is $r_k(m)\ge r_i(m)$. Let $l\ge1$. We use induction on $k$, and the case $k=i$ is clear. By \eqref{eq:rec} the difference of the two sides grows by
\[
d_k\bigl(r_i(l)\,r_{k+2}(m-1)-r_i(m)\,r_{k+2}(l-1)\bigr)
\]
when $k$ is replaced by $k+1$. By \eqref{eq:sum} the second factor is
\[
\sum_{p<i}d_p\bigl(r_{p+2}(l-1)\,r_{k+2}(m-1)-r_{p+2}(m-1)\,r_{k+2}(l-1)\bigr),
\]
and this is nonnegative by the induction hypothesis for $l-1$.

(b) By \eqref{eq:sum} it suffices to show that $r_{p+2}(m)\,r_{k+1}(m+1)\ge r_{p+2}(m+1)\,r_{k+1}(m)$ for $p<k$. This is (a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frac}]
We use induction on $m$. Let
\[
P=r_k(m+1),\quad U=r_{k+1}(m+1),\quad W=r_{k+2}(m),\quad A=r_k(m+2),\quad Y=r_{k+1}(m).
\]
Then $U=P+d_kW$, and $PU\ge AY$ by Lemma~\ref{lem:minor}(b). We have to show that $U^2\ge AW$.

If $m=0$, then $W=Y=1$ and $U^2\ge PU\ge A$. If $k=0$, then $A=0$. So let $m\ge1$ and $k\ge1$, and let $Z=r_{k+3}(m-1)$. Then $W=Y+d_{k+1}Z$, and $W^2\ge UZ$ by the induction hypothesis. Hence
\begin{align*}
U(U^2-AW)&=U(PU-AY)+d_kU^2W-d_{k+1}A\,UZ\\
&\ge d_kU^2W-d_{k+1}AW^2\ \ge\ d_kW(U^2-AW),
\end{align*}
because $d_{k+1}\le d_k$. So $P(U^2-AW)=(U-d_kW)(U^2-AW)\ge0$, and $P>0$ since $k\ge1$.
\end{proof}

\section{Uniquely sorted permutations}
Let
\[
K(z)=\sum_{i\ge0}\frac{(-1)^iz^{2i}}{i!\,(i+1)!}=\frac{J_1(2z)}z .
\]

\begin{lemma}[Davis {\cite{da}}]\label{lem:gf}
We have
\[
\sum_{N\ge0}\ \sum_{a+b=2N}A_{N+1}(a+1)\,\frac{z^a\,w^b}{a!\,b!}=\frac{K(z)\,K(w)}{K(z+w)} .
\]
\end{lemma}
\begin{proof}
We repeat the argument of \cite{da} in a short form. By \cite{dem} (see \cite[Proposition~2.1]{si}) the number $A_{N+1}(\ell)$ counts the pairs of a perfect matching of $2N+2$ points on a circle, numbered from $0$ to $2N+1$, that contains the chord $\{0,\ell\}$, and an acyclic orientation of its crossing graph whose only source is this chord. The chord separates $a=\ell-1$ from $b=2N+1-\ell$ of the other points.

The coefficient of $z^{2i}/(2i)!$ in $K(z)$ is $(-1)^i$ times the $i$th Catalan number, which counts the noncrossing matchings of $2i$ points. Let $U_{2N}$ be the number of pairs of a perfect matching of $2N$ points and an acyclic orientation of its crossing graph, and let $U(z)=\sum_NU_{2N}z^{2N}/(2N)!$. In the product $K(z)U(z)$ we choose a noncrossing matching on a subset of the points and an oriented matching on the complement, and we let all crossings between them point away from the first matching. So we count oriented matchings with a marked set of sources, and the sign is $-1$ to the number of marked sources. A nonempty acyclic graph has a source, so everything cancels except for the empty matching. Hence $U(z)=1/K(z)$. Since only the number of points is important, $1/K(z+w)$ is the generating function for points on two arcs.

In $K(z)K(w)/K(z+w)$ only the sources can be marked that do not cross the distinguished chord. So this series counts the oriented matchings in which every source crosses the distinguished chord. If we add this chord and let its crossings point away from it, then it becomes the only source.
\end{proof}

We dehomogenize. Let $\kappa_k(i)=\dfrac{(-1)^i(k+1)!}{i!\,(k+1+i)!}$, so that $K(z)=\sum_i\kappa_0(i)z^{2i}$, and let $K_k(y)=\sum_i\kappa_k(i)y^i$.

\begin{lemma}\label{lem:prod}
Let $b_k=\dfrac{2\,(2k+1)!}{k!^2\,(k+1)!\,(k+2)!}$. Then
\[
K(z)K(w)=\sum_{k\ge0}b_k\,(zw)^k\,K_k\bigl((z+w)^2\bigr).
\]
\end{lemma}
\begin{proof}
This is a form of Gegenbauer's product formula for Bessel functions. Here is a direct proof. We compare the parts of degree $2M$. Let $T_M(a,k)=b_k\,\kappa_k(M-k)\binom{2M-2k}{a-k}$, where the binomial coefficient is $0$ for $k>a$. The coefficient of $z^aw^{2M-a}$ on the right-hand side is $F_M(a)=\sum_{k=0}^MT_M(a,k)$. For $0\le k\le M$ we have
\[
(a+2)(a+4)\,T_{M+1}(a+2,k)+4\,T_M(a,k)=k(k+2)\,T_{M+1}(a+2,k)-(k+1)(k+3)\,T_{M+1}(a+2,k+1),
\]
which is checked directly. The term $(a+2)(a+4)T_{M+1}(a+2,M+1)$ is equal to $(M+1)(M+3)T_{M+1}(a+2,M+1)$, because $T_{M+1}(a+2,M+1)=0$ unless $a+2=M+1$. We take the sum over $k$ and obtain $(a+2)(a+4)F_{M+1}(a+2)=-4F_M(a)$. The coefficients of the left-hand side satisfy the same recursion, because $(2i+2)(2i+4)\kappa_0(i+1)=-4\kappa_0(i)$. For $a=0$ both coefficients are $\kappa_0(M)$. For $a=1$ both are $0$, because $b_0=b_1=1$ and $2M\kappa_0(M)+\kappa_1(M-1)=0$ for $M\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dem}]
For $N=0$ there is nothing to show, so let $N\ge1$. Let $r_k(m)$ be the coefficient of $y^m$ in $K_k(y)/K_0(y)$. From
\[
\kappa_{k+1}(i+1)=\kappa_k(i+1)+d_k\,\kappa_{k+2}(i),\qquad d_k=\frac1{(k+2)(k+3)},
\]
it follows that these numbers satisfy \eqref{eq:rec}. By Lemmas \ref{lem:gf} and~\ref{lem:prod},
\[
\sum_{a+b=2N}A_{N+1}(a+1)\frac{z^aw^b}{a!\,b!}=\sum_{k=0}^N\gamma_k\,(zw)^k(z+w)^{2N-2k},\qquad\gamma_k=b_k\,r_k(N-k).
\]
We put $w=1$ and apply Theorem~\ref{thm:main} with $n=2N$. Since $a!\,b!=(2N)!/\binom{2N}a$, the conclusion of that theorem is the claim. So we have to show that $(\gamma_k)\in\ULC(2N)$. We have $\gamma_0=0$ and $\gamma_k>0$ for $1\le k\le N$. So there are no internal zeros, and it suffices to consider $k-1,k,k+1$ with $2\le k\le N-1$. Let $m=N-k\ge1$ and $\beta_k=b_k/\binom{2N}k$. From
\[
\frac{b_{k+1}}{b_k}=\frac{4k+6}{(k+1)(k+2)(k+3)}
\]
we obtain
\[
\frac{\beta_{k-1}\beta_{k+1}}{\beta_k^2}=\lambda:=\frac{(2k+3)(k+1)(k+2m+1)}{(2k+1)(k+3)(k+2m)} .
\]
We need $\lambda\,r_{k-1}(m+1)\,r_{k+1}(m-1)\le r_k(m)^2$.

Let $m\ge2$. The denominator of $\lambda$ minus the numerator is $4mk-5k-3$, and this is positive. So $\lambda\le1$, and the claim follows from Theorem~\ref{thm:frac}, because the numbers $d_k$ are decreasing.

Let $m=1$. By \eqref{eq:rec} and induction on $k$ we have $r_k(1)=\dfrac k{2(k+2)}$ and $r_k(2)=\dfrac k{6(k+3)}$. So the claim is
\[
\frac{(2k+3)(k+1)}{(2k+1)(k+2)}\cdot\frac{k-1}{6(k+2)}\le\frac{k^2}{4(k+2)^2},
\]
that is, $2k^3-3k^2+4k+6\ge0$, which is true for $k\ge2$.
\end{proof}

\begin{remark}
For $\nu>-1/2$ let $K^{(\nu)}(z)=\sum_i(-1)^iz^{2i}/(i!\,(\nu+1)(\nu+2)\cdots(\nu+i))$. In exact calculations for eight values of $\nu$ between $-1/4$ and $200$ and all $N\le22$, the numbers $a!\,b!\,[z^aw^b]\,K^{(\nu)}(z)K^{(\nu)}(w)/K^{(\nu)}(z+w)$ with $a+b=2N$ were log-concave in $a$. The proof above does not work for large~$\nu$, because then the part that corresponds to $\beta_k$ is not log-concave. We do not know whether the statement is true for all $\nu>-1/2$.
\end{remark}

\section{Formalization and checks}
\begin{sloppypar}
Theorems~\ref{thm:main} and~\ref{thm:frac}, the example for $n=4$, and the part of the proof of Theorem~\ref{thm:dem} after Lemma~\ref{lem:gf} are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. The files are in the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{f3402ea3d1a6674f14602935add79be9bfc7abaf}). The main definitions and statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
structure IsULC (n : Nat) (u : Nat -> Real) : Prop where
  nonneg : forall k, 0 <= u k
  zero : forall k, n < k -> u k = 0
  niz : forall i j k, i <= j -> j <= k ->
    u i != 0 -> u k != 0 -> u j != 0
  lc : forall k, k + 2 <= n ->
    u k / n.choose k * (u (k + 2) / n.choose (k + 2))
      <= (u (k + 1) / n.choose (k + 1)) ^ 2

def gammaPoly (n : Nat) (g : Nat -> Real) : Polynomial Real :=
  sum k in range (n / 2 + 1), C (g k) * (X ^ k * (1 + X) ^ (n - 2 * k))

theorem gamma_ulc (n : Nat) (g : Nat -> Real)
    (hs : forall k, n < 2 * k -> g k = 0) (hg : IsULC n g) :
    IsULC n fun a => (gammaPoly n g).coeff a

theorem order_sharp :
    IsULC 5 exG /\ not (IsULC 4 fun a => (gammaPoly 4 exG).coeff a)

def fr (d : Nat -> Real) : Nat -> Nat -> Real
  | 0, _ => 1
  | m + 1, k => sum j in range k, d j * fr d m (j + 2)

theorem fr_antidiag (hd : forall j, 0 < d j)
    (hm : forall j, d (j + 1) <= d j) (m : Nat) : forall k,
    fr d (m + 2) k * fr d m (k + 2) <= fr d (m + 1) (k + 1) ^ 2

def row (N : Nat) : Polynomial Real :=
  sum M in range (N + 1), C (ei (N - M)) * ((1 + X) ^ (2 * (N - M))
    * sum i in range (M + 1), C (kap 0 i * kap 0 (M - i)) * X ^ (2 * i))

theorem row_ulc (N : Nat) : IsULC (2 * N) fun a => (row N).coeff a
\end{verbatim}
}
\begin{sloppypar}
All names are in the namespace \texttt{GammaULC}. Here \texttt{fr d m k} is $r_k(m)$, \texttt{exG} is $(1,50,1000)$, \texttt{kap k i} is $\kappa_k(i)$, and \texttt{ei m} is the coefficient of $y^m$ in $1/K_0(y)$. So \texttt{row N} is the part of degree $2N$ of $K(z)K(w)/K(z+w)$ at $w=1$. Lemma~\ref{lem:point} is \texttt{point}, and Lemma~\ref{lem:prod} is \texttt{product\_formula}. Lemma~\ref{lem:gf} and the definition of the numbers $A_{N+1}(\ell)$ by permutations are not formalized here. A formal proof of the conjecture about permutations itself is in the project open-math-agents \cite{oma}. It was made by others, and it uses the approach of Davis.
\end{sloppypar}

{\raggedright The files are \path{Proofs/GuGamma.lean}, \path{Proofs/GuWeight.lean}, \path{Proofs/GuPoint.lean}, \path{Proofs/GuMain.lean}, \path{Proofs/GuFrac.lean}, and \path{Proofs/GuBessel.lean}. The file \path{Proofs/Check/GammaULC.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.\par}

Before we had the proof, we checked Theorem~\ref{thm:main} exactly for all $n\le45$ and for $n\in\{60,61,80,81,100,101\}$. For this we used the coefficients of the products $V_iV_j$ in $c_a^2-c_{a-1}c_{a+1}$, so that the check covers all sequences $(\gamma_k)$. We also calculated the numbers in Lemma~\ref{lem:gf} for $N\le7$. For $N\le4$ they agree with the numbers of uniquely sorted permutations that we counted directly from the definition. We searched for earlier versions of Theorems~\ref{thm:main} and~\ref{thm:frac} on 26 December 2026 (arXiv, OpenAlex, Semantic Scholar, Zenodo, and GitHub) and found none. Of the paper \cite{lx} we could read only the abstract, the introduction with the main theorems, and parts of the other sections.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic; Version~1 was reviewed with Gemini, Google) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{99}\raggedright
\bibitem{bfj} P.~Br\"and\'en, L.~Ferroni, and K.~Jochemko, \emph{Preservation of inequalities under Hadamard products}, Trans.\ Amer.\ Math.\ Soc., published online 22 September 2026. \url{https://doi.org/10.1090/tran/9683}; \href{https://arxiv.org/abs/2408.12386}{arXiv:2408.12386}. We use the numbering of the second arXiv version.
\bibitem{da} C.~Davis, \emph{Defant--Engen--Miller's Lassalle refinement conjecture}, 2026. \url{https://github.com/1337isnot1337/solved-conjectures/tree/main/results/defant-engen-miller-lassalle}, \url{https://itsdavis.com/solved-conjectures/results/defant-engen-miller-lassalle/}.
\bibitem{dem} C.~Defant, M.~Engen, and J.~A.~Miller, \emph{Stack-sorting, set partitions, and Lassalle's sequence}, J.~Combin.\ Theory Ser.~A \textbf{175} (2020), 105275. \url{https://doi.org/10.1016/j.jcta.2020.105275}; \href{https://arxiv.org/abs/1809.01340}{arXiv:1809.01340}.
\bibitem{fpv} L.~Ferroni, G.~Panova, and L.~Venturello, \emph{Preservation of log-concavity on gamma polynomials}, Proc.\ Amer.\ Math.\ Soc.\ \textbf{154} (2026), no.~2, 455--468. \url{https://doi.org/10.1090/proc/17396}; \href{https://arxiv.org/abs/2502.08948}{arXiv:2502.08948}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{lx} Y.~Liu and Q.~Xiao, \emph{Preservation of log-concavity on linear transformations}, Discrete Math.\ \textbf{349} (2026), no.~7, 115083. \url{https://doi.org/10.1016/j.disc.2026.115083}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\bibitem{oma} \emph{open-math-agents}, \path{proofs/arxiv-1809.01340.lean}, 2026. \url{https://github.com/lefttosolve2/open-math-agents}.
\bibitem{si} M.~Singhal, \emph{Unimodality of a refinement of Lassalle's sequence}, 2020. \href{https://arxiv.org/abs/2008.08222}{arXiv:2008.08222}.
\end{thebibliography}
\end{document}